\pdfoutput=1
\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage[varbb]{newpxmath}
\usepackage{mathrsfs}
\DeclareFontFamily{U}{rsfs}{\skewchar\font127 }
\DeclareFontShape{U}{rsfs}{m}{n}{<-6>rsfs5 <6-8>rsfs7 <8->rsfs10}{}
\usepackage{microtype}
\usepackage[letterpaper,textwidth=5.7in,textheight=8.7in,centering]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{20,50,120}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\crefformat{equation}{#2(#1)#3}
\Crefformat{equation}{#2(#1)#3}
\usepackage{etoolbox}

\makeatletter
\def\@settitle{\begin{center}\baselineskip17\p@\relax\normalfont\LARGE\bfseries\@title\end{center}}
\def\@setauthors{\vskip12\p@\begin{center}\normalfont\large\authors\par\vskip7\p@
  \normalfont\small\authoraffiliations\end{center}}
\def\@setabstracta{\ifvoid\abstractbox\else\skip@28\p@\advance\skip@-\lastskip
  \advance\skip@-\baselineskip\vskip\skip@\box\abstractbox\prevdepth\z@\fi}
\renewcommand\section{\@startsection{section}{1}{\z@}{2.2\linespacing\@plus.6\linespacing}{1.1\linespacing}{\normalfont\Large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{1.6\linespacing\@plus.4\linespacing}{.8\linespacing}{\normalfont\large\bfseries}}
\def\@seccntformat#1{\csname the#1\endcsname\hskip.8em\relax}
\makeatother

\newcommand{\shortlastlinefill}{\setlength{\parfillskip}{0pt plus 0.75\textwidth}}
\shortlastlinefill
\makeatletter
\apptocmd{\@trivlist}{\shortlastlinefill}{}{\PackageWarning{main}{Could not patch trivlist}}
\makeatother
\renewenvironment{quote}{\list{}{\leftmargin=0pt\rightmargin=0pt}\item\relax\centering\itshape}{\endlist}
\apptocmd{\abstract}{\setlength{\parfillskip}{0pt plus 0.7\linewidth}}{}{\PackageWarning{main}{Could not patch abstract}}

\apptocmd{\thebibliography}{\raggedright}{}{\PackageWarning{main}{Could not patch thebibliography}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\begin{document}

\title{Complemented von Neumann algebras are injective}

\author{Sichen Wang}
\newcommand{\authoraffiliations}{%
\begin{tabular}{@{}r@{\quad}l@{}}
Shenzhen MSU-BIT University, Shenzhen, China&\texttt{wsc@smbu.edu.cn}\\
The Chinese University of Hong Kong, Shenzhen, China&\texttt{sichenwang@cuhk.edu.cn}
\end{tabular}}
\hypersetup{pdftitle={Complemented von Neumann algebras are injective},pdfauthor={Sichen Wang}}


\begin{abstract}
We prove that whenever a C$^*$-algebra admits a bounded linear projection onto
a von Neumann subalgebra, it admits a contractive one, that is, a conditional
expectation. When the C$^*$-algebra is $B(H)$, this means that every
complemented von Neumann algebra is injective, which solves the bounded
projection problem raised by Pisier in 1992 and by Christensen and Sinclair in
1994. It follows that the group von Neumann algebra of a discrete group $G$ is
complemented in $B(\ell^2G)$ if and only if $G$ is amenable.

\end{abstract}

\maketitle

\section{Introduction}
\label{sec:introduction}

Connes proved that a von Neumann algebra with separable predual is injective
if and only if it is hyperfinite, that is, the weak$^*$ closure of an
increasing union of finite-dimensional $*$-subalgebras \cite{Connes1976} (see
also \cite[IV.2.6.2]{Blackadar2006}). This equivalence is central to the
classification of injective factors. \emph{Injectivity} of a nonzero von
Neumann algebra $M\subset B(H)$ means that there is a projection of norm one
from $B(H)$ onto $M$, that is, a linear map $E\colon B(H)\to M$ with
$E|_M=\mathrm{id}_M$ and $\|E\|=1$, called a \emph{conditional expectation}. Every
projection onto $M$ fixes $1_M$ and therefore has norm at least one, so
injectivity asks for a projection of the smallest possible norm. We say that
$M$ is \emph{complemented} in $B(H)$ if there is a bounded projection from $B(H)$
onto $M$, whatever its norm. Pisier \cite{Pisier1992} and Christensen and
Sinclair \cite{ChristensenSinclair1994} asked whether complementation already
implies injectivity:
\begin{quote}
Is every nonzero von Neumann algebra that is complemented in $B(H)$
injective?
\end{quote}
Pop, Sinclair and Smith call this question the bounded projection problem
\cite[\S6]{PopSinclairSmith2000}. A positive answer means that injectivity, a
property of $M$ alone \cite[Theorem~2.7]{HakedaTomiyama1967}, is determined by
the position of $M$ in $B(H)$ as a Banach subspace. For an inclusion of von
Neumann algebras, Problem~11 in Pisier's list of open problems asks whether a
subalgebra that is the range of a bounded projection is also the range of a
contractive one \cite[p.~436]{Pisier2020}. We answer both questions in the
affirmative.

A projection from $B(H)$ onto $M$ was known to force injectivity under either
of two conditions that every conditional expectation satisfies. A linear map
$\Phi$ between C$^*$-algebras is completely bounded if $\|\Phi\|_{\rm
cb}=\sup_k\|\Phi^{(k)}\|<\infty$, where the amplification $\Phi^{(k)}$ applies
$\Phi$ to each entry of a $k\times k$ matrix, and a conditional expectation
$E$ has $\|E\|_{\rm cb}=\|E\|=1$ because it is completely positive
\cite[II.6.10.2]{Blackadar2006}. A projection $E$ onto $M$ is \emph{$M$-bimodular} if
$E(axb)=aE(x)b$ for $a,b\in M$ and $x\in B(H)$, and every conditional
expectation is $M$-bimodular by a theorem of Tomiyama
\cite[Theorem~1]{Tomiyama1957}. Pisier \cite[Corollaire~5]{Pisier1993} and
Christensen and Sinclair \cite[Theorem~3.1]{ChristensenSinclair1994} proved
independently that a completely bounded projection from $B(H)$ onto $M$ forces
$M$ to be injective, and Bunce and Paschke had shown the same for a bounded
$M$-bimodular projection \cite[Theorem~2]{BuncePaschke1978a}. The proof of
Christensen and Sinclair obtains such a bimodular projection from a completely
bounded one by averaging. The problem is therefore whether a bounded
projection onto $M$ can always be replaced by a completely bounded one, or by
a bounded $M$-bimodular one.

When $M$ is properly infinite, Christensen and Sinclair obtained a completely
bounded projection from a bounded one
\cite[Corollary~3.2]{ChristensenSinclair1994}, and since von Neumann algebras
of type~I are injective \cite[IV.2.2.10]{Blackadar2006}, the problem reduces
to algebras of type $\mathrm{II}_1$. For these, positive answers were known
only when $M$ has additional structure, such as an isomorphism $M\cong
M\bar\otimes M$ \cite{Pisier1992} or $M\cong M_n(M)$ for some $n\ge2$
\cite[Corollary~4.6]{HaagerupPisier1993}, a decomposition of $M$ as a tensor
product of two algebras of type $\mathrm{II}_1$
\cite[Corollary~3.2]{ChristensenSinclair1994}, or, for factors, a nontrivial
fundamental group \cite[Corollary~8]{ChristensenWang2014}. Christensen
\cite[Theorem~3.1]{Christensen2001} treated $\mathrm{II}_1$ factors with
property $\Gamma$ in any unital ambient C$^*$-algebra, and Pop, Sinclair and
Smith \cite[Theorem~6.5]{PopSinclairSmith2000} treated separably acting
$\mathrm{II}_1$ factors in $B(H)$ containing a hyperfinite subfactor that
satisfies their norming condition, both by averaging over groups of unitaries
in $M$. We show that no such structure is needed. A bounded projection from
any C$^*$-algebra onto a von Neumann subalgebra can be replaced by one of norm
at most one.

\begin{theorem}
\label{thm:main}
Let $A$ be a C$^*$-algebra and let $M\subset A$ be a C$^*$-subalgebra that is
a von Neumann algebra. If there is a bounded linear map $P\colon A\to M$ with
$P|_M=\mathrm{id}_M$, then there is a linear map $E\colon A\to M$ with
$E|_M=\mathrm{id}_M$ and $\|E\|\le1$.
\end{theorem}

When $M\ne0$, the map $E$ has norm one because $E(1_M)=1_M$, so it is a
conditional expectation from $A$ onto $M$, positive and $M$-bimodular by
Tomiyama's theorem \cite[II.6.10.2]{Blackadar2006}. For $A=B(H)$,
\Cref{thm:main} answers the bounded projection problem.

\begin{corollary}
\label[corollary]{cor:injective}
Let $M\subset B(H)$ be a nonzero von Neumann algebra. Then $M$ is
complemented in $B(H)$ if and only if $M$ is injective. Consequently the
projection constant of $M$ in $B(H)$, the infimum of $\|P\|$ over all bounded
projections $P$ from $B(H)$ onto $M$, is $1$ if $M$ is injective and $\infty$
otherwise.
\end{corollary}

\begin{proof}
An injective $M$ is complemented. Conversely, if $M$ is complemented,
\Cref{thm:main} gives a projection from $B(H)$ onto $M$ of norm at most one,
hence of norm one, so $M$ is injective. Since every projection onto $M$ has
norm at least one, the projection constant is $1$ when $M$ is injective.
Otherwise there is no bounded projection onto $M$, and the infimum is taken
over the empty set.
\end{proof}

For $M\cong M\bar\otimes M$ this dichotomy was proved by Pisier
\cite{Pisier1992}. Together with Connes' theorem, \Cref{cor:injective} also
shows that the hyperfinite $\mathrm{II}_1$ factor is, up to isomorphism, the
only $\mathrm{II}_1$ factor with separable predual that is complemented in
$B(H)$.

\Cref{thm:main} allows any ambient C$^*$-algebra $A$, with projections onto
$M$, conditional expectations and complementation defined as for $B(H)$. The
hypothesis that $M$ is a von Neumann algebra cannot be dropped, however, even
for $A=B(H)$. By an example of Huruya \cite{Huruya1984} and an observation of
Frank and Paulsen \cite[\S3]{FrankPaulsen2003}, there is a commutative
C$^*$-subalgebra of $B(H)$ that is the range of a completely bounded
projection from $B(H)$ but of no projection of norm one. For inclusions of von
Neumann algebras, Pisier showed that a completely bounded projection yields a
conditional expectation when the subalgebra is semifinite
\cite[Theorem~1.1]{Pisier1995}, and he noted that it was open whether a
bounded projection suffices \cite[p.~140]{Pisier1995}. Haagerup and,
independently, Christensen and Sinclair removed the semifiniteness assumption
\cite[p.~152]{Pisier1995}, and the theorem of Christensen and Sinclair allows
an arbitrary ambient C$^*$-algebra
\cite[Theorem~5.1]{ChristensenSinclair1995}. \Cref{thm:main} answers Pisier's
question, Problem~11 of \cite{Pisier2020}, in the affirmative.

In his discussion of Problem~11, Pisier asked whether the group von Neumann
algebra $L(G)\subset B(\ell^2G)$ of a discrete group $G$, generated by the
left regular representation, fails to be complemented in $B(\ell^2G)$
whenever $G$ is not amenable, that is, whenever $\ell^\infty(G)$ has no
$G$-invariant mean \cite[p.~436]{Pisier2020}. He noted that this follows from
a theorem of Haagerup and Pisier on free group factors when $G$ contains the
free group $\mathbb F_2$ \cite[Corollary~4.7]{HaagerupPisier1993}.

\begin{corollary}
\label[corollary]{cor:groups}
Let $G$ be a discrete group. Then $L(G)$ is complemented in $B(\ell^2G)$ if
and only if $G$ is amenable.
\end{corollary}

\begin{proof}
The von Neumann algebra $L(G)$ is injective if and only if $G$ is amenable
\cite[Proposition~3.5]{AnantharamanDelaroche1995}, so the corollary follows
from \Cref{cor:injective}.
\end{proof}

Since \Cref{thm:main} allows ambient algebras other than $B(\ell^2G)$,
\Cref{cor:groups} extends to subgroups $K\le G$, with $B(\ell^2G)$ replaced by
the basic construction of $L(K)\subset L(G)$. The basic construction is the
von Neumann algebra on $\ell^2G$ generated by $L(G)$ and the orthogonal
projection onto $\ell^2K$, and it is $B(\ell^2G)$ when $K=\{e\}$.
Anantharaman-Delaroche \cite[Proposition~3.5]{AnantharamanDelaroche1995} and
Monod and Popa \cite[Definition~4 and Corollary~7]{MonodPopa2003} showed that
there is a conditional expectation from the basic construction onto $L(G)$
exactly when $K$ is co-amenable in $G$, that is, $\ell^\infty(G/K)$ has a
$G$-invariant mean. By \Cref{thm:main}, $L(G)$ is therefore complemented in
the basic construction if and only if $K$ is co-amenable in $G$.

In the main case of the proof of \Cref{thm:main}, $M$ is of type
$\mathrm{II}_1$ with separable predual, and by passing to the corner $1_MA1_M$
we may assume that $A$ is unital and $1_A\in M$ (\Cref{sec:harmonic}). From
the given bounded projection $P$ we construct an $M$-bimodular projection $Q$
from $A$ onto $M$ with $\|Q\|\le\|P\|$. A bounded $M$-bimodular map from $A$
into $M$ is completely bounded with the same norm \cite[Lemma~2.3(i) and
Theorem~2.10]{PopSinclairSmith2000}, so the theorem of Christensen and
Sinclair for completely bounded projections (\Cref{thm:cb}) gives a
conditional expectation from $A$ onto $M$.

We obtain the bimodularity of $Q$ one side at a time, beginning on the right.
A map $\Phi\colon A\to M$ is \emph{right $M$-modular} if $\Phi(xa)=\Phi(x)a$, and
\emph{left $M$-modular} if $\Phi(ax)=a\Phi(x)$, for $x\in A$ and $a\in M$. Averaging
the functions $u\mapsto P(xu)u^*$ over the unitary group $\mathcal U(M)$ of
$M$ against a left-invariant mean would give a right $M$-modular projection,
because $P(xvu)u^*=\big(P(xvu)(vu)^*\big)v$ for $v\in\mathcal U(M)$ and the
unitaries span $M$. When $\mathcal U(M)$ is amenable for the norm topology, such
a mean is available, since the functions $u\mapsto\omega(P(xu)u^*)$, for
$\omega$ in the predual $M_*$, are Lipschitz for the norm. But then $\mathcal
U(M)$ is amenable for the coarser weak$^*$ topology as well, which happens
only when $M$ is hyperfinite \cite{deLaHarpe1979}, in which case $M$ is
already injective. The arguments of Christensen and of Pop, Sinclair and Smith
average over smaller groups, which gives modularity over the C$^*$-algebras
these groups generate, and the rest of each argument uses property $\Gamma$ or
the norming subfactor.

We average instead against a single probability measure on $\mathcal U(M)$ and
look for projections fixed by this average. For a countably supported
probability measure $\mu$ on $\mathcal U(M)$, a bounded linear map $\Phi\colon
A\to M$ is \emph{$\mu$-harmonic} if
\begin{equation}
\label{eq:harmonic}
\Phi(x)=\int\Phi(xu)u^*\,d\mu(u)\qquad(x\in A).
\end{equation}
The definition applies equally to maps of $M$ into itself, and evaluating
\Cref{eq:harmonic} at $xa$ shows that, for a $\mu$-harmonic $\Phi$, each map
$a\mapsto\Phi(xa)$ of $M$ into itself is again $\mu$-harmonic. Fix a faithful
normal tracial state $\tau$ on $M$, which exists because $M$ is finite with
separable predual \cite[III.2.5.8]{Blackadar2006}, and write
$\|a\|_2=\tau(a^*a)^{1/2}$ for the $2$-norm. The Liouville theorem of
\cite{OpenAI2026}, stated as \Cref{thm:liouville}, provides one such measure
$\mu$, depending only on $(M,\tau)$, for which every bounded linear
$\mu$-harmonic map $T\colon M\to M$ that is continuous on bounded sets for the
$2$-norm satisfies $T(a)=T(1)a$. Taking a pointwise weak$^*$ cluster point of
the Ces\`aro means of the iterates of the average in \Cref{eq:harmonic}, as in
\cite{OpenAI2026}, we obtain from $P$ a $\mu$-harmonic projection $\bar P$
with $\|\bar P\|\le\|P\|$ (\Cref{lem:averaging}). If every map $a\mapsto\bar
P(xa)$ were continuous on bounded sets for the $2$-norm, $\bar P$ would be
right $M$-modular.

For a bounded projection $P$, the maps $a\mapsto P(xa)$ need not have this
continuity (\Cref{ex:discontinuous}), and when $A=B(H)$ and $M$ is a von
Neumann subalgebra of $B(H)$ of type $\mathrm{II}_1$, no bounded projection
from $B(H)$ onto $M$ is normal \cite[Theorem~3.1]{PopSinclairSmith2000}. But
\Cref{thm:liouville} needs continuity only in the variable $a$, and the new
step of the proof is to obtain it there by taking normal parts in $a$ while
preserving $\mu$-harmonicity. Takesaki showed that there is a central
projection $z$ in the bidual $M^{**}$ such that, for every $\psi\in M^*$,
extended to a normal functional on $M^{**}$, the functional
$\psi_n(a)=\psi(za)$ on $M$ is normal, and $\psi_n=\psi$ when $\psi$ is normal
\cite[Theorem~3]{Takesaki1958}. We call $\psi_n$ the \emph{normal part} of $\psi$.
For $x\in A$ and $\omega\in M_*$, let $\psi(a)=\omega(\bar P(xa))$. The
equations $\omega(R(x))=\psi_n(1)$ determine an element $R(x)$ of $M$, and $R$
is a projection from $A$ onto $M$ with $\|R\|\le\|\bar P\|$
(\Cref{lem:normal}). Magajna used the same formula to extend functionals on
bimodules without increasing their norm \cite{Magajna1999}. Because $z$ is
central, taking normal parts commutes with multiplication of the argument by
elements of $M$ on either side. The commutation with left multiplication gives
$\omega(R(xa))=\psi_n(a)$, so each map $a\mapsto R(xa)$ is normal and hence
continuous on bounded sets for the $2$-norm
\cite[Corollary~III.10]{Akemann1967}. Tested against $\omega$,
\Cref{eq:harmonic} for $\bar P$ at $xb$ is an identity between functionals of
$b\in M$. Taking normal parts term by term and evaluating at $b=1$ gives
\Cref{eq:harmonic} for $R$, by the commutation with right multiplication and
the formula for $\omega(R(xa))$. \Cref{thm:liouville} then yields
$R(xa)=R(x)a$.

Since $R$ is right $M$-modular, the map $R^\sharp(x)=R(x^*)^*$ is left
$M$-modular, and averaging and taking normal parts both preserve left
modularity, because a left multiplier $b\in M$ can be taken out of the average
and absorbed into the normal functional $\omega(b\,\cdot\,)$. Applying
\Cref{lem:averaging,lem:normal} to $R^\sharp$ therefore gives a projection
that is both left and right $M$-modular, the projection $Q$ of
\Cref{prop:bimodular}. The construction uses only the involution of $A$ and
multiplication by elements of $M$, which is why $A$ can be an arbitrary
C$^*$-algebra.

\Cref{sec:decomposition} removes the restrictions on $M$. Finite algebras are
cut by central projections into summands with faithful normal tracial states.
Each summand is then approximated by subalgebras with separable predual, as in
the proof of \cite[Theorem~3.1]{Christensen2001}. For properly infinite
algebras, averaging over signed permutation matrices, adapted from the proof
of \cite[Proposition~4.4]{HaagerupPisier1993}, gives a completely bounded
projection directly.

This paper was first made public on November 30, 2026. De la Salle has since
posted on his web page an independent proof of \Cref{thm:main} by a different
method \cite{delaSalle2026}, where he also reports that Ozawa and OpenAI have
solved the bounded projection problem.

Every numbered statement of this paper, including the quoted
\Cref{thm:liouville,thm:cb}, has also been formalized in Lean 4, using only the
standard axioms of Lean. The code is available at
\url{https://github.com/sichen-wang/complemented-von-neumann-lean}, with a
table matching each statement to its Lean counterpart.

\section{Harmonic Projections}
\label{sec:harmonic}

In place of the invariant mean discussed in \Cref{sec:introduction}, we
average against a single probability measure $\mu$ on the unitary group
$\mathcal U(M)$, given by the Liouville theorem (\Cref{thm:liouville}).
Ces\`aro means of iterated averages against $\mu$ produce from any bounded
projection a $\mu$-harmonic projection of no larger norm (\Cref{lem:averaging}).

Throughout \Crefrange{sec:harmonic}{sec:decomposition} we assume, as we may,
that $M\ne0$, that $A$ is unital, and that $1_A\in M$. Indeed, if $M=0$,
\Cref{thm:main} holds with $E=0$. Otherwise $1_M$ is a projection in $A$, and
$M$ is contained in the corner $1_MA1_M$, a unital C$^*$-algebra with unit
$1_M$. A bounded projection from $A$ onto $M$ restricts to one from the corner
onto $M$, and a conditional expectation $E_0$ from the corner onto $M$ extends
to the conditional expectation $x\mapsto E_0(1_Mx1_M)$ from $A$ onto $M$.

From here through \Cref{prop:bimodular}, $M$ is of type $\mathrm{II}_1$ with
separable predual, and $\tau$ is a fixed faithful normal tracial state on $M$.
Such a state exists because $M$ is finite and countably decomposable
\cite[III.2.5.8]{Blackadar2006}.

\begin{theorem}[{\cite[Theorems~2.1 and~3.3]{OpenAI2026}}]
\label{thm:liouville}
Let $M$ be a von Neumann algebra of type $\mathrm{II}_1$ with separable
predual and let $\tau$ be a faithful normal tracial state on $M$. There is a
countably supported probability measure $\mu$ on $\mathcal U(M)$ such that
every bounded linear map $T\colon M\to M$ that is $\mu$-harmonic in the sense
of \Cref{eq:harmonic} and continuous on bounded sets for the $2$-norm
$\|a\|_2=\tau(a^*a)^{1/2}$ satisfies $T(a)=T(1)a$ for all $a\in M$.
\end{theorem}

The measure is constructed in \cite[Theorem~2.1]{OpenAI2026}, where the type
$\mathrm{II}_1$ hypothesis is used, and the conclusion is proved in
\cite[Theorem~3.3]{OpenAI2026}. We fix such a measure $\mu$ and, for a bounded
linear map $\Phi\colon A\to M$, define $D\Phi\colon A\to M$ by
\[
(D\Phi)(x)=\int\Phi(xu)u^*\,d\mu(u)\qquad(x\in A).
\]
Since $\mu$ is countably supported, the integral is the sum
$\sum_u\mu(\{u\})\Phi(xu)u^*$ over the atoms $u$ of $\mu$, which converges in
norm, and $D\Phi$ is a bounded linear map with $\|D\Phi\|\le\|\Phi\|$. In this notation, the
$\mu$-harmonic maps are exactly the fixed points of $D$.

The names $\mu$-harmonic and Liouville theorem come from functions on
$\mathcal U(M)$. For a bounded linear map $\Phi\colon A\to M$ and $x\in A$,
the bounded function $f(w)=\Phi(xw)w^*$ on $\mathcal U(M)$ satisfies
$\int f(wu)\,d\mu(u)=(D\Phi)(xw)w^*$. Hence $\Phi$ is $\mu$-harmonic if and
only if every such $f$ is $\mu$-harmonic in the usual sense,
$f(w)=\int f(wu)\,d\mu(u)$ for all $w\in\mathcal U(M)$ (for the converse take
$w=1$). For $T$ as in \Cref{thm:liouville}, these bounded $\mu$-harmonic
functions $w\mapsto T(aw)w^*$, $a\in M$, are constant, as in the classical
Liouville theorem, since $T(aw)w^*=T(1)aww^*=T(a)$.

\begin{lemma}
\label[lemma]{lem:averaging}
Let $P\colon A\to M$ be a bounded projection. There is a $\mu$-harmonic
projection $\bar P\colon A\to M$ with $\|\bar P\|\le\|P\|$. If $P$ is left
$M$-modular, then so is $\bar P$.
\end{lemma}

\begin{proof}
Following the proof of \cite[Proposition~5.2]{OpenAI2026}, we take Ces\`aro
means of the iterates $D^jP$ and pass to a pointwise weak$^*$ cluster point.
If $\Phi$ is a projection, then so is $D\Phi$, because $\Phi(au)u^*=auu^*=a$
for $a\in M$ and $u\in\mathcal U(M)$. Hence each $D^jP$ is a projection of norm
at most $\|P\|$, and so is each mean $P_m=m^{-1}\sum_{j=0}^{m-1}D^jP$. These
means are almost fixed by $D$, since the differences $D^{j+1}P-D^jP$ telescope
to give
\[
DP_m-P_m=\frac1m\,(D^mP-P),
\]
and hence $\|DP_m-P_m\|\le2\|P\|/m$.

For each $x\in A$ the values $P_m(x)$ lie in the ball of radius
$\|P\|\|x\|$ in $M$, which is weak$^*$ compact. By Tychonoff's theorem the
sequence $(P_m)$ therefore has a pointwise weak$^*$ cluster point $\bar P$, the
limit of a subnet $(P_{m_i})$ along which $m_i\to\infty$. As a pointwise limit
of projections, $\bar P$ is a projection, and $\|\bar P\|\le\|P\|$ because
balls of $M$ are weak$^*$ closed. It remains to show that $D\bar P=\bar P$.
Since $\|DP_{m_i}-P_{m_i}\|\le2\|P\|/m_i\to0$, the net $(DP_{m_i})$ converges
pointwise weak$^*$ to $\bar P$, so it suffices to show that this net also
converges to $D\bar P$. Let $x\in A$ and $\omega\in M_*$. In the sum
$\omega((DP_{m_i})(x))=\sum_u\mu(\{u\})\,\omega(P_{m_i}(xu)u^*)$, each term
converges to the corresponding term for $\bar P$, because
$y\mapsto\omega(yu^*)$ is normal, and the term indexed by $u$ is bounded by
$\mu(\{u\})\|P\|\|\omega\|\|x\|$ for every $i$. Since these bounds are
summable, the sums converge to $\omega((D\bar P)(x))$.

\looseness=-1
Finally, if $\Phi$ is left $M$-modular, then
$(D\Phi)(bx)=\int\Phi(bxu)u^*\,d\mu(u)=b\,(D\Phi)(x)$ for $b\in M$ and $x\in A$,
so $D\Phi$ is left $M$-modular as well. Thus left modularity passes from $P$
to every $P_m$, and then to $\bar P$ because left multiplication by $b$ is
weak$^*$ continuous on $M$.
\end{proof}

Evaluating $D\bar P=\bar P$ at $xa$ shows that for every $x\in A$ the map
$a\mapsto\bar P(xa)$ on $M$ is again $\mu$-harmonic. If these maps were also
continuous on bounded sets for the $2$-norm, \Cref{thm:liouville} would apply
to all of them with the same measure $\mu$ and give $\bar P(xa)=\bar P(x)a$
for all $x\in A$ and $a\in M$, so $\bar P$ would be right $M$-modular. For a
bounded projection $P$, the maps $a\mapsto P(xa)$ need not have this
continuity, as the following example shows.

\begin{example}
\label[example]{ex:discontinuous}
Let $M_0$ be a $\mathrm{II}_1$ factor with separable predual and a faithful
normal tracial state $\tau_0$, let $A=M_0\oplus M_0$, and let
$M=\{(a,a):a\in M_0\}$. Choose nonzero projections $q_1\ge q_2\ge\cdots$ in
$M_0$ with $\tau_0(q_j)\to0$, and let $\varphi$ be a cluster point, in the
weak$^*$ topology of $M_0^*$, of the states $\tau_0(q_k\,\cdot\,q_k)/\tau_0(q_k)$.
Then $P(y_1,y_2)=(c,c)$ with $c=y_1+\varphi(y_2-y_1)1$ is a bounded projection
from $A$ onto $M$, and for $x=(0,1)$ the map
$(a,a)\mapsto P(x(a,a))=\varphi(a)(1,1)$ is not continuous on the unit ball of
$M$ for the $2$-norm.
\end{example}

Indeed, $P$ is linear and is the identity on $M$, and it has norm at most $3$
because $|\varphi(y_2-y_1)|\le\|y_1\|+\|y_2\|$. Moreover
$P(x(a,a))=P(0,a)=\varphi(a)(1,1)$. For fixed $j$, the $k$-th state takes the
value $1$ at $q_j$ whenever $k\ge j$, because then $q_kq_jq_k=q_k$, and
therefore $\varphi(q_j)=1$. For the faithful normal tracial state
$(a,a)\mapsto\tau_0(a)$ of $M$, the elements $(q_j,q_j)$ of the unit ball of
$M$ have $2$-norm $\tau_0(q_j)^{1/2}\to0$, while their images all equal
$(1,1)$.

\section{Normal Parts}
\label{sec:normal}

Every bounded normal map of $M$ into itself has the continuity that fails in
\Cref{ex:discontinuous} (see the proof of \Cref{lem:normal}). By
\Cref{thm:liouville}, a $\mu$-harmonic projection $R\colon A\to M$ is
therefore right $M$-modular as soon as every map $a\mapsto R(xa)$ is normal.
We obtain such an $R$ from a $\mu$-harmonic projection $\bar P$ given by
\Cref{lem:averaging}, by passing to normal parts of the functionals
$a\mapsto\omega(\bar P(xa))$, $\omega\in M_*$ (\Cref{lem:normal}). Taking
normal parts commutes with multiplication of the argument by elements of $M$
on either side, so $R$ is again $\mu$-harmonic.

We regard each $\psi\in M^*$ as a normal functional on the bidual
$M^{**}=(M^*)^*$, a von Neumann algebra that contains $M$ as a weak$^*$ dense
C$^*$-subalgebra \cite[III.5.2]{Blackadar2006}. Takesaki
showed that there is a central projection $z\in M^{**}$ such that, for every
$\psi\in M^*$, the functional $\psi_n(a)=\psi(za)$ on $M$ is normal, and
$\psi_n=\psi$ when $\psi$ is normal \cite[Theorem~3]{Takesaki1958}. We
call $\psi_n$ the normal part of $\psi$. The map $\psi\mapsto\psi_n$ is
linear, and $\|\psi_n\|\le\|\psi\|$ since $\|z\|\le1$.

For $\psi\in M^*$ and $b\in M$ we write $\psi(b\,\cdot\,)$ and
$\psi(\,\cdot\,b)$ for the functionals $c\mapsto\psi(bc)$ and
$c\mapsto\psi(cb)$ on $M$. Since multiplication by $b$ on either side is
weak$^*$ continuous on $M^{**}$ and $M$ is weak$^*$ dense in $M^{**}$, the
normal extensions of these functionals to $M^{**}$ are given by the same
formulas. For $a\in M$ their values at $za$ are
$\psi(bza)=\psi(zba)=\psi_n(ba)$, because $z$ is central, and
$\psi(zab)=\psi_n(ab)$. Thus
\begin{equation}
\label{eq:translation}
\big(\psi(b\,\cdot\,)\big)_n=\psi_n(b\,\cdot\,),\qquad
\big(\psi(\,\cdot\,b)\big)_n=\psi_n(\,\cdot\,b)\qquad(\psi\in M^*,\ b\in M).
\end{equation}
Johnson, Kadison and Ringrose used a central projection of the bidual with
this compatibility to obtain cocycles that are normal in each variable
\cite[proof of Lemma~5.4]{JohnsonKadisonRingrose1972}. Magajna used such
normal parts to extend functionals on bimodules without increasing their norm
\cite[Lemma~3.1]{Magajna1999}, and the map $R$ below is given by his formula,
applied to the functionals $\omega\circ\bar P$.

For a bounded linear map $\Phi\colon A\to M$, $x\in A$ and $\omega\in M_*$, we
write $\omega(\Phi(x\,\cdot\,))$ for the functional $a\mapsto\omega(\Phi(xa))$
in $M^*$.

\begin{lemma}
\label[lemma]{lem:normal}
Let $\bar P\colon A\to M$ be a $\mu$-harmonic projection. For each $x\in A$
there is a unique $R(x)\in M$ such that
\[
\omega(R(x))=\big(\omega(\bar P(x\,\cdot\,))\big)_n(1)\qquad(\omega\in M_*).
\]
The map $R\colon A\to M$ is a right $M$-modular projection with
$\|R\|\le\|\bar P\|$. If $\bar P$ is left $M$-modular, then so is $R$.
\end{lemma}

\begin{proof}
After checking that $R$ is a well-defined projection, we show that each map
$a\mapsto R(xa)$ is normal and that $R$ is again $\mu$-harmonic, so that
\Cref{thm:liouville} applies to these maps.

Since normal parts do not increase norms, for each $x\in A$ the linear
functional $\omega\mapsto(\omega(\bar P(x\,\cdot\,)))_n(1)$ on $M_*$ has norm
at most $\|\bar P\|\|x\|$, so it is given by a unique $R(x)\in(M_*)^*=M$. The
map $R$ is linear, since $\bar P$ and $\psi\mapsto\psi_n$ are, and
$\|R\|\le\|\bar P\|$. For $a\in M$ the functional $\omega(\bar P(a\,\cdot\,))$
is the normal functional $\omega(a\,\cdot\,)$, which is its own normal part,
so $\omega(R(a))=\omega(a)$ for every $\omega\in M_*$, that is, $R(a)=a$.

To see that the maps $a\mapsto R(xa)$ are normal, let $x\in A$, $a\in M$ and
$\omega\in M_*$, and put $\psi=\omega(\bar P(x\,\cdot\,))$. Then
$\omega(\bar P(xa\,\cdot\,))=\psi(a\,\cdot\,)$, and by \Cref{eq:translation}
the normal part of $\psi(a\,\cdot\,)$ takes the value $\psi_n(a)$ at $1$. The
definition of $R$ therefore gives
\begin{equation}
\label{eq:normal-orbit}
\omega(R(xa))=\big(\omega(\bar P(x\,\cdot\,))\big)_n(a)
\qquad(x\in A,\ a\in M,\ \omega\in M_*).
\end{equation}
For each $\omega\in M_*$ the right-hand side is a normal functional of $a$, so
each map $a\mapsto R(xa)$ is normal.

The identity $DR=R$ follows from $D\bar P=\bar P$ by taking normal parts
term by term. Let $x\in A$ and $\omega\in M_*$, and for $u\in\mathcal U(M)$
let $\chi_u\in M^*$ be defined by ${\chi_u(b)=\omega(\bar P(xb)u^*)}$.
Evaluating $D\bar P=\bar P$ at $xb$ for $b\in M$ gives
$\omega(\bar P(xb))=\sum_u\mu(\{u\})\,\chi_u(bu)$, so
\[
\omega(\bar P(x\,\cdot\,))=\sum_u\mu(\{u\})\,\chi_u(\,\cdot\,u)
\]
in $M^*$, the
sum converging in norm because the term indexed by $u$ has norm at most
$\mu(\{u\})\|\omega\|\|\bar P\|\|x\|$. By the second identity in
\Cref{eq:translation}, and by \Cref{eq:normal-orbit} with the normal
functional $\omega(\,\cdot\,u^*)$ in place of $\omega$ and with $a=u$,
\begin{equation}
\label{eq:chi}
\big(\chi_u(\,\cdot\,u)\big)_n(1)=(\chi_u)_n(u)=\omega(R(xu)u^*).
\end{equation}
Since $\psi\mapsto\psi_n(1)$ is a bounded linear functional on $M^*$, it may be
applied to the sum term by term, and \Cref{eq:chi} gives
\[
\omega(R(x))=\big(\omega(\bar P(x\,\cdot\,))\big)_n(1)
=\sum_u\mu(\{u\})\,\omega(R(xu)u^*)=\omega\big((DR)(x)\big).
\]
As $\omega$ is arbitrary, $(DR)(x)=R(x)$.

To apply \Cref{thm:liouville}, fix $x\in A$ and let $T(a)=R(xa)$ for
$a\in M$. The map $T\colon M\to M$ is bounded,
linear and normal, hence strong$^*$ continuous on bounded sets
\cite[Corollary~III.10]{Akemann1967}. On bounded subsets of $M$ the strong$^*$
topology is given by the $2$-norm \cite[III.2.5.21--22]{Blackadar2006}, so $T$
is continuous on bounded sets for the $2$-norm. Evaluating $DR=R$ at $xa$
shows that $T$ is $\mu$-harmonic, and \Cref{thm:liouville} gives
$T(a)=T(1)a$, that is, $R(xa)=R(x)a$.

\looseness=-1
Finally, suppose that $\bar P$ is left $M$-modular, and let $b\in M$, $x\in A$
and $\omega\in M_*$. Then $\omega(\bar P(bxc))=\omega(b\bar P(xc))$ for
$c\in M$, and the definition of $R(x)$, applied to the normal functional
$\omega(b\,\cdot\,)$, gives
$\omega(bR(x))=(\omega(\bar P(bx\,\cdot\,)))_n(1)=\omega(R(bx))$. Hence
$R(bx)=bR(x)$.
\end{proof}

\begin{proposition}
\label[proposition]{prop:bimodular}
Let $M$ be of type $\mathrm{II}_1$ with separable predual, and let
$P\colon A\to M$ be a bounded projection. There is an $M$-bimodular projection
$Q\colon A\to M$ with $\|Q\|_{\rm cb}\le\|P\|$.
\end{proposition}

\begin{proof}
\Cref{lem:averaging,lem:normal} give a right $M$-modular projection
$R\colon A\to M$ with $\|R\|\le\|P\|$. The map $R^\sharp(x)=R(x^*)^*$ is a
projection from $A$ onto $M$ with $\|R^\sharp\|=\|R\|$, and it is left
$M$-modular, since
\[
R^\sharp(bx)=R(x^*b^*)^*=\big(R(x^*)b^*\big)^*=bR^\sharp(x)
\qquad(b\in M,\ x\in A).
\]
Applying the same two lemmas to $R^\sharp$ gives a right $M$-modular
projection $Q\colon A\to M$ with $\|Q\|\le\|R^\sharp\|\le\|P\|$. Both lemmas
preserve left $M$-modularity, so $Q$ is $M$-bimodular. A
bounded $M$-bimodular map from $A$ into $M$ is completely bounded with the
same norm \cite[Lemma~2.3(i) and Theorem~2.10]{PopSinclairSmith2000}, so
$\|Q\|_{\rm cb}=\|Q\|\le\|P\|$.
\end{proof}

It remains to replace the completely bounded projection $Q$ by a conditional
expectation, which is possible by a theorem of Christensen and Sinclair.

\begin{theorem}[{\cite[Theorem~5.1]{ChristensenSinclair1995}}]
\label{thm:cb}
Let $A$ be a unital C$^*$-algebra and let $M\subset A$ be a C$^*$-subalgebra
that is a von Neumann algebra, with $1_A\in M$. If there is a completely
bounded projection from $A$ onto $M$, then there is a conditional expectation
from $A$ onto $M$.
\end{theorem}

Together, \Cref{prop:bimodular} and \Cref{thm:cb} prove \Cref{thm:main} when
$M$ is of type $\mathrm{II}_1$ with separable predual.

\section{Type Decomposition}
\label{sec:decomposition}

To pass from the case treated in \Cref{sec:normal} to an arbitrary $M$, we fix
a bounded projection $P\colon A\to M$ and decompose $M$ by central
projections. For a nonzero central projection $p$ of $M$, the corner $pAp$ is
a unital C$^*$-algebra with unit $p$ that contains the von Neumann algebra
$pM=pMp$, and $y\mapsto pP(y)$ is a projection from $pAp$ onto $pM$ of norm
at most $\|P\|$.

Conditional expectations from such corners combine into one from $A$ onto
$M$. Let $(p_i)$ be mutually orthogonal nonzero central projections of $M$
with sum $1$, and for each $i$ let $E_i$ be a conditional expectation from
$p_iAp_i$ onto $p_iM$. Since the $p_i$ are central, $M$ is the product of the
algebras $p_iM$, and
\[
E(x)=\big(E_i(p_ixp_i)\big)_i\in\prod_ip_iM=M\qquad(x\in A)
\]
defines a linear map $E\colon A\to M$ with
$\|E(x)\|=\sup_i\|E_i(p_ixp_i)\|\le\|x\|$. For $a\in M$ we have
$p_iap_i=p_ia$, so $E(a)=(p_ia)_i=a$. Hence $E$ is a conditional expectation
from $A$ onto $M$. By \cite[III.1.4.1]{Blackadar2006}, $M$ is the direct sum
of its finite part and its properly infinite part, so it suffices to prove
\Cref{thm:main} when $M$ is finite and when $M$ is properly infinite.

\subsection{Finite Algebras}
\label{sec:finite}

When $M$ is finite and has separable predual, the type decomposition of $M$
\cite[III.1.4.6--7]{Blackadar2006} gives a central projection $p$ of $M$ such
that $pM$ is of type~I and $(1-p)M$ is of type $\mathrm{II}_1$. If $p\ne0$,
the type~I algebra $pM$ is injective \cite[IV.2.2.10]{Blackadar2006}, so
there is a conditional expectation from $pAp$ onto $pM$
\cite[IV.2.1.3]{Blackadar2006}. If $p\ne1$, the type $\mathrm{II}_1$ algebra
$(1-p)M$ has separable predual, so \Cref{prop:bimodular}, applied to the
projection $y\mapsto(1-p)P(y)$, gives a completely bounded projection from
$(1-p)A(1-p)$ onto $(1-p)M$, and \Cref{thm:cb} replaces it by a conditional
expectation. The conditional expectations onto the nonzero summands combine
into one from $A$ onto $M$.

When $M$ has a faithful normal tracial state $\tau$, we follow the proof of
\cite[Theorem~3.1]{Christensen2001} and obtain a conditional expectation from
$A$ onto $M$ as a limit of conditional expectations onto subalgebras with
separable predual. For a finite set $F\subset M$, let $M_F$ be the von
Neumann subalgebra of $M$ generated by $F$ and $1$. There is a conditional
expectation from $M$ onto $M_F$ \cite[III.4.7.8]{Blackadar2006}, and its
composition with $P$ is a bounded projection from $A$ onto $M_F$. The algebra
$M_F$ is finite, because $\tau$ restricts to a faithful normal tracial state
on it. To see that $M_F$ has separable predual, let $\hat1\in L^2(M_F,\tau)$
be the vector given by the unit. The products of elements of $F$ and their
adjoints, together with $1$, form a countable set whose linear span is
weak$^*$ dense in $M_F$. If $\xi\in L^2(M_F,\tau)$ is orthogonal to $c\hat1$
for every such product $c$, then the normal functional
$a\mapsto\langle a\hat1,\xi\rangle$ vanishes on this span and hence on $M_F$,
so $\xi=0$ because $M_F\hat1$ is dense. Thus $L^2(M_F,\tau)$ is separable,
and since $M_F$ acts faithfully and normally on this space, its predual is
separable. By the case of separable predual, there is a conditional expectation
$E_F$ from $A$ onto $M_F$.

The maps $E_F$, regarded as maps from $A$ into $M$, have norm at most one and
form a net indexed by the finite subsets of $M$ ordered by inclusion. As in
the proof of \Cref{lem:averaging}, this net has a pointwise weak$^*$ cluster
point $E\colon A\to M$ with $\|E\|\le1$. For $a\in M$ we have $E_F(a)=a$ as
soon as $a\in F$, so $E(a)=a$. Thus $E$ is a conditional expectation from $A$
onto $M$.

Finally, a general finite $M$ is the direct sum of central summands that have
faithful normal tracial states. To see this, choose a maximal family $(p_i)$
of mutually orthogonal projections in the center of $M$, each the support of
a normal state of the center. If $p=1-\sum_ip_i$ were nonzero, there would be
a normal state $\omega$ of the center with $\omega(p)>0$, and the support of
the normal state $\omega(p\,\cdot\,)/\omega(p)$ would lie under $p$, contrary
to maximality. Thus $\sum_ip_i=1$. For each $i$, a normal state of the center
with support $p_i$ is faithful on the center of $p_iM$. Composed with the
center-valued trace of $p_iM$, which is faithful and normal
\cite[III.2.5.7]{Blackadar2006}, it gives a faithful normal tracial state on
$p_iM$. By the previous case, applied to $p_iM\subset p_iAp_i$, there is a
conditional expectation from $p_iAp_i$ onto $p_iM$ for each $i$, and these
combine into one from $A$ onto $M$.

\subsection{Properly Infinite Algebras}
\label{sec:properly-infinite}

Christensen and Sinclair proved that a properly infinite von Neumann
subalgebra of $B(H)$ is injective if it is complemented in $B(H)$
\cite[Corollary~3.2]{ChristensenSinclair1994}. For a properly infinite $M$ in
a general $A$, we adapt the averaging argument of Haagerup and Pisier
\cite[proof of Proposition~4.4]{HaagerupPisier1993} to obtain, for each $n$, a
projection $Q_n$ from $A$ onto $M$ with $\|Q_n^{(k)}\|\le\|P\|$ for all
$k\le n$. A pointwise weak$^*$ cluster point of the sequence $(Q_n)$ is then
completely bounded.

For each $n\ge1$, the unit of the properly infinite algebra $M$ is the sum
of $n$ mutually orthogonal projections in $M$ equivalent to $1$
\cite[III.1.3.5]{Blackadar2006}, so there are $v_1,\dots,v_n\in M$ with
$v_i^*v_j=\delta_{ij}1$ and $\sum_iv_iv_i^*=1$. The
map $\theta([x_{ij}])=\sum_{i,j}v_ix_{ij}v_j^*$ is a $*$-isomorphism of
$M_n(A)$ onto $A$ with inverse $x\mapsto[v_i^*xv_j]$, and it maps $M_n(M)$
onto $M$. Hence $S=\theta^{-1}\circ P\circ\theta$ is a projection from
$M_n(A)$ onto $M_n(M)$ with $\|S\|=\|P\|$.

We average $S$ over the group $\mathcal G_n$ of signed permutation matrices in
$M_n(\mathbb C)$, regarded as a finite group of unitaries in $M_n(M)$, and
put
\[
\bar S(X)=\frac1{|\mathcal G_n|^2}\sum_{g,h\in\mathcal G_n}g^*S(gXh)h^*
\qquad(X\in M_n(A)).
\]
Since $\mathcal G_n\subset M_n(M)$ and $S$ is the identity on $M_n(M)$,
$\bar S$ is a projection from $M_n(A)$ onto $M_n(M)$, and
$\|\bar S\|\le\|S\|=\|P\|$ because $g$ and $h$ are unitary. For
$g_0,h_0\in\mathcal G_n$, reindexing the sum by $(g,h)\mapsto(gg_0,h_0h)$
gives $\bar S(g_0Xh_0)=g_0\bar S(X)h_0$. Twice a matrix unit is the
difference of two signed permutation matrices that differ only in one entry,
so $\mathcal G_n$ spans $M_n(\mathbb C)$, and $\bar S$ is
$M_n(\mathbb C)$-bimodular.

To read off $Q_n$ from $\bar S$, let $e_{ij}$ be the matrix units of
$M_n(\mathbb C)$, write $e_{ij}\otimes x$ for the matrix with $x\in A$ in the
$(i,j)$ entry and $0$ elsewhere, and let $Q_n(x)$ be the $(1,1)$ entry of
$\bar S(e_{11}\otimes x)$. Multiplying a matrix on the left by $e_{i1}$ and
on the right by $e_{1j}$ moves its $(1,1)$ entry to the $(i,j)$ position and
replaces all other entries by $0$, so the bimodularity of $\bar S$ gives
\[
\bar S(e_{ij}\otimes x)=\bar S\big(e_{i1}(e_{11}\otimes x)e_{1j}\big)
=e_{i1}\bar S(e_{11}\otimes x)e_{1j}=e_{ij}\otimes Q_n(x).
\]
The matrices $e_{ij}\otimes x$ span $M_n(A)$, so $\bar S=Q_n^{(n)}$. As
$\bar S$ maps $M_n(A)$ into $M_n(M)$ and is the identity on $M_n(M)$, $Q_n$
is a projection from $A$ onto $M$. For $k\le n$, $Q_n^{(k)}$ is the
restriction of $Q_n^{(n)}$ to the matrices supported in the upper left
$k\times k$ corner of $M_n(A)$, which form an isometric copy of $M_k(A)$.
Therefore
\begin{equation}
\label{eq:matrix-bound}
\|Q_n^{(k)}\|\le\|Q_n^{(n)}\|=\|\bar S\|\le\|P\|\qquad(k\le n).
\end{equation}

Taking $k=1$ in \Cref{eq:matrix-bound} shows that the maps $Q_n$ have norm at
most $\|P\|$, so, as in the proof of \Cref{lem:averaging}, the sequence
$(Q_n)$ has a pointwise weak$^*$ cluster point $Q\colon A\to M$, the limit of
a subnet along which $n\to\infty$. Like every $Q_n$, the map $Q$ is the
identity on $M$. Fix $k$ and $X\in M_k(A)$. Along the subnet, the matrices
$Q_n^{(k)}(X)$ converge entrywise weak$^*$ to $Q^{(k)}(X)$, and by
\Cref{eq:matrix-bound} their norms are eventually at most $\|P\|\|X\|$. The
weak$^*$ topology of the von Neumann algebra $M_k(M)$ is the entrywise
weak$^*$ topology, and the balls of $M_k(M)$ are weak$^*$ closed, so
$\|Q^{(k)}(X)\|\le\|P\|\|X\|$. Hence $Q$ is a completely bounded projection
from $A$ onto $M$, and \Cref{thm:cb} replaces it by a conditional
expectation. The finite case was treated in \Cref{sec:finite}, so by the
reduction at the beginning of this section the proof of \Cref{thm:main} is
complete.

\section*{AI Methodology Statement}
The author used ChatGPT and Codex from OpenAI and Claude Code from Anthropic to help organize and polish the exposition of this paper, based on the author's own drafts. The same tools assisted in surveying the related literature, in understanding the current state of research in this area, in flagging possible errors in draft proofs, and in suggesting simpler proofs of some statements. The author checked, revised, and finalized every statement, proof, and reference in the paper. The Lean formalization was written almost entirely by these tools. Lean checks its proofs, and the author checked that its definitions and theorem statements match those in the paper. The author takes full responsibility for the content of the submission.

\clearpage
\enlargethispage{2\baselineskip}
\bibliographystyle{amsalpha}
\bibliography{bib/references}

\end{document}